\documentclass[11pt]{amsart}

\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\newcommand{\F}{\mathbb{F}}
\newcommand{\STS}{\mathrm{STS}}
\newcommand{\AG}{\mathrm{AG}}

\newcommand{\cl}{\operatorname{cl}}

\hypersetup{pdftitle={Residual Resolvability and Fractional Class Covers in Steiner Triple Systems of Order 27},
  pdfauthor={Xidan Song}, pdfsubject={Combinatorial design theory}}
\title[Residual resolvability and fractional class covers]{Residual Resolvability and Fractional Class Covers in Steiner Triple Systems of Order 27}
\author{Xidan Song}
\address{School of Computer Science, Wuhan University}
\email{liuqingdamafen@whu.edu.cn}
\thanks{ORCID: \href{https://orcid.org/0000-0003-2612-6296}{0000-0003-2612-6296}.
Copyright 2026 Xidan Song. Licensed under
\href{https://creativecommons.org/licenses/by-sa/4.0/}{CC BY-SA 4.0}.}
\date{December 4, 2026}
\begin{document}
\begin{abstract}
Tomar conjectured that the affine space $\mathrm{AG}(3,3)$ is the only
Steiner triple system of order 27 in which the blocks disjoint from each
block admit a resolution. We construct a nonaffine counterexample and
give a residual resolution at each of its 117 blocks. A class cover is a
family of parallel classes covering every pair of disjoint blocks exactly
once. A counting argument rules out even a nonnegative fractional class
cover in our example, whereas the affine system admits one. The obstruction
in the example uses only constraints incident with two blocks. A reproducible sample gives
29 further pairwise nonisomorphic counterexamples. In 26 of them, every
pair of disjoint blocks admits residual resolutions that agree on a parallel
class through that pair, yet no global class cover exists.
\end{abstract}
\maketitle

\section{Introduction}
Suppose a maximal arc of degree $3$ exists in a projective plane of order
$12$. Its $27$ points and the triples cut out by its secants form a Steiner
triple system. Each of the $130$ points outside the arc determines a parallel
class: the secants through that point partition the arc into nine triples.
Two disjoint triples lie on secants meeting in a unique point outside the
arc. The resulting family of parallel classes therefore covers each disjoint
pair of triples exactly once. Tonchev characterized maximal-arc designs
through families of compatible resolutions~\cite{Ton17}.

Tomar calls a family with the disjoint-pair property a \emph{class cover}
and conjectures that no Steiner triple system of order $27$ admits one
\cite[Conjecture~8.4]{Tom26}. A necessary condition can be tested one
block at a time. For each block $t$, the ten cover classes through $t$
must partition its $80$ disjoint partners into ten parallel classes on the
other $24$ points. Tomar proved that the affine system $\AG(3,3)$ has no
class cover and conjectured that it is the only system satisfying this
necessary condition at every block~\cite[Theorem~5.3 and Conjecture~8.5]{Tom26}.

\begin{theorem}\label{thm:main}
There exists a nonaffine Steiner triple system of order $27$ that is
residually resolvable at each of its $117$ blocks.
\end{theorem}

We give explicit coordinates for such a system. A three-point closure
distinguishes it from affine space, and its residual resolutions are
certified by a list of partitions. To determine what prevents a class
cover, we also allow nonnegative real weights on parallel classes,
requiring the weights on each disjoint pair of blocks to sum to one.

\begin{theorem}\label{thm:nocover}
The system constructed in Theorem~\ref{thm:main} has no fractional class
cover.
\end{theorem}

Section~\ref{sec:nocover} proves Theorem~\ref{thm:nocover} by counting
coloured blocks in three affine planes inside the system. It also gives
an explicit fractional cover of $\AG(3,3)$. For our example, a second
proof uses only equations incident with two disjoint blocks. The two
blocks are individually resolvable, but their choices of a common parallel
class are incompatible.

In Section~\ref{sec:sampling} we exhibit $29$ further nonisomorphic
counterexamples to Conjecture~8.5. In $26$ of these, every disjoint pair of
blocks can agree on its common parallel class when the local resolutions
are chosen for that particular pair. None admits a class cover. These
examples leave Conjecture~8.4 open.

\section{Preliminaries}\label{sec:prelim}

A \emph{Steiner triple system} $\STS(v)$ is a set of $3$-subsets, the
\emph{blocks}, of a $v$-set of \emph{points}, such that every pair of points
lies in exactly one block. A \emph{parallel class} is a set of blocks that
partitions the point set, and a \emph{resolution} is a partition of the
blocks into parallel classes.

An $\STS(27)$ has
\[
\frac{\binom{27}{2}}{3}=117
\]
blocks. Each point lies in $13$ blocks, so a block $t$ meets
$3\cdot 12=36$ other blocks and is disjoint from $117-1-36=80$ of them.
Hence there are
\[
\frac{117\cdot 80}{2}=4680
\]
pairs of disjoint blocks. A parallel class consists of $9$ blocks and covers
$\binom92=36$ of these pairs.

\begin{definition}
An $\STS(27)$ is \emph{residually resolvable at a block $t$} if the $80$
blocks disjoint from $t$ split into ten sets of eight blocks, each of which
partitions the $24$ points outside $t$.
\end{definition}

\begin{definition}[{\cite[Definition~5.1]{Tom26}}]
A \emph{class cover} of an $\STS(27)$ is a family of parallel classes such
that any two disjoint blocks lie in exactly one class of the family.
\end{definition}

Residual resolvability is a condition on one block at a time. A class
cover imposes simultaneous conditions on all blocks. The following counts describe the local and global exact cover problems.

\begin{lemma}\label{lem:residual}
Let $\mathcal S$ be an $\STS(27)$ and let $t$ be a block. Then $\mathcal S$
is residually resolvable at $t$ if and only if there are ten parallel
classes containing $t$ whose other blocks are exactly the $80$ blocks
disjoint from $t$.
\end{lemma}

\begin{proof}
A set of eight blocks disjoint from $t$ partitions the $24$ points outside
$t$ if and only if, together with $t$, it partitions all $27$ points, that
is, if and only if it is a parallel class containing $t$ with $t$ removed.
\end{proof}

\begin{lemma}\label{lem:cover}
A class cover of an $\STS(27)$ has exactly $130$ members, and every block lies in exactly $10$ of
them.
\end{lemma}

\begin{proof}
Every member covers $36$ of the
$4680$ disjoint pairs, so a class cover has $4680/36=130$ members. A block
$t$ is disjoint from $80$ blocks, and each member containing $t$ accounts
for $8$ of them, so exactly $80/8=10$ members contain $t$.
\end{proof}

\begin{lemma}[{\cite[Section~8]{Tom26}}]\label{lem:coverimplies}
An $\STS(27)$ with a class cover is residually resolvable at every block.
\end{lemma}

\begin{proof}
Fix $t$. For each of the $80$ blocks $u$ disjoint from $t$, exactly one member
of the cover contains both $t$ and $u$. The ten members containing $t$
therefore use the $80$ blocks disjoint from $t$ exactly once each, and
Lemma~\ref{lem:residual} applies.
\end{proof}

Together with Tomar's exclusion of an affine class cover, this lemma explains
why Conjecture~8.5 would have implied Conjecture~8.4.

\section{The construction}\label{sec:construction}

Let $P=\F_3^2$, with the base points labelled
\[
i=3u+v\qquad (u,v\in\F_3)
\]
in lexicographic order. The twelve lines of $\AG(2,3)$ are the triples
\[
\begin{gathered}
\{0,1,2\},\ \{0,3,6\},\ \{0,4,8\},\ \{0,5,7\},\ \{1,3,8\},\ \{1,4,7\},\\
\{1,5,6\},\ \{2,3,7\},\ \{2,4,6\},\ \{2,5,8\},\ \{3,4,5\},\ \{6,7,8\}.
\end{gathered}
\]
Take the point set $X=P\times\F_3$ and write the point $(i,x)$ as the
integer $3i+x$, so that $X=\{0,1,\dots,26\}$. For each base label $i$ put
\[
F_i=\{(i,0),(i,1),(i,2)\}=\{3i,3i+1,3i+2\};
\]
these are the nine \emph{fibres}. The blocks are
\begin{enumerate}
\item the nine fibres $F_i$;
\item for each line $\{i,j,k\}$ of $\AG(2,3)$, written with $i<j<k$, and for
all $x,y\in\F_3$, the block
\[
\{(i,x),(j,y),(k,x+y)\}.
\]
\end{enumerate}
There are $9+12\cdot 9=117$ blocks.

\begin{proposition}\label{prop:sts}
These $117$ blocks form an $\STS(27)$.
\end{proposition}

\begin{proof}
Two points of the same fibre lie in the fibre block, and in no block of the
second kind, because such a block meets each fibre in at most one point. Now
take two points $(p,a)$ and $(q,b)$ with $p\ne q$. They lie on a unique line
of $\AG(2,3)$, say $\{i,j,k\}$ with $i<j<k$. Exactly one block of the second
kind on that line contains both points, because the rule fixes the third
coordinate from the other two:
\[
\begin{array}{c|c}
\text{positions of }p,q & \text{the block}\\ \hline
i,j & \{(i,a),(j,b),(k,a+b)\}\\
i,k & \{(i,a),(j,b-a),(k,b)\}\\
j,k & \{(i,b-a),(j,a),(k,b)\}.
\end{array}
\]
Hence every pair of points lies in exactly one block, and since each block
contains three pairs, the number of blocks is $\binom{27}{2}/3=117$.
\end{proof}

In this instance of the transversal-design construction~\cite[Theorem~3.8]{JT19},
one adjoins a copy of $\F_3$
to each base point and replaces each base block by nine blocks, using the
addition table of $\F_3$ as the Latin square. The choice made here is that on
each line the fibre of the \emph{largest} index receives the sum.
Propositions~\ref{prop:nonaffine} and~\ref{prop:untwisted} show that changing
the sign of this sum changes the isomorphism type.

\subsection{The system is not affine}

For a set $Y$ of points, let $\cl(Y)$ be the smallest set containing $Y$ and
closed under the operation that adjoins, to two points, the third point of
their block. This closure is an isomorphism invariant. In $\AG(3,3)$ the
closure of three points is contained in their affine hull, so it has at most
$3^2=9$ points.

In our system, starting from $0=3\cdot0+0$, $4=3\cdot1+1$ and
$9=3\cdot3+0$, the first two rounds give
\[
\begin{array}{c|c|c}
\text{round} & \text{pairs used} & \text{new points}\\ \hline
1 & (0,4),(0,9),(4,9) & 7,18,25\\
2 & (0,25),(7,18),(7,25),(4,18),(7,9) & 13,14,15,17,22
\end{array}
\]
so that $\cl(\{0,4,9\})$ has $11$ points after two rounds, and $27$ points
after four.

\begin{proposition}\label{prop:nonaffine}
The system of Proposition~\ref{prop:sts} is not isomorphic to $\AG(3,3)$.
\end{proposition}

\begin{proof}
The closure of $\{0,4,9\}$ has more than $9$ points, while the closure of any
three points of $\AG(3,3)$ has at most $9$. An isomorphism carries closures
to closures.
\end{proof}

Two further invariants separate the two systems. The
rank over $\F_3$ of the $27\times117$ point--block incidence matrix is $24$
here and $23$ for $\AG(3,3)$, and the number of parallel classes is $7009$
here and $17641$ for $\AG(3,3)$. The latter value agrees with
Colbourn, Magliveras and Mathon~\cite[p.~444]{CMM92} and is reproduced by our
enumeration, which is an independent check of the enumeration code.

\subsection{Why the twist matters}

Replace the rule $\{(i,x),(j,y),(k,x+y)\}$ by the symmetric rule
$\{(i,x),(j,y),(k,-x-y)\}$, so that the three coordinates sum to $0$
independently of the order of the base points. Call the result the
\emph{untwisted tripling}.

\begin{proposition}\label{prop:untwisted}
The untwisted tripling of $\AG(2,3)$ is isomorphic to $\AG(3,3)$.
\end{proposition}

\begin{proof}
Identify the point $(i,x)$ with $(u,v,x)\in\F_3^3$, where $i=3u+v$.
Three distinct vectors in $\F_3^3$ lie on an affine line exactly when their
sum is zero. A fibre is such a line. A nonvertical affine line projects to
three distinct collinear base points, and its fibre coordinates sum to
zero. These are precisely the untwisted blocks.
\end{proof}

\subsection{Structure of the system}

The nine fibres form a parallel class. The automorphism group has order $72$
and three point orbits, of sizes $18$, $3$ and $6$:
\[
\begin{gathered}
\{0,1,2,3,4,5,9,10,11,12,13,14,18,19,20,21,22,23\},\\
\{6,15,24\},\qquad \{7,8,16,17,25,26\}.
\end{gathered}
\]
The union of the two smaller orbits is the point set of a subsystem of order
$9$, namely the three fibres $F_2,F_5,F_8$ together with the nine blocks on
the base line $\{2,5,8\}$. This subsystem is fixed setwise by the whole
automorphism group, and the block $\{6,15,24\}$ inside it is fixed as well.
The system has exactly $15$ subsystems of order $9$: the twelve unions of the
three fibres over a base line, and three further ones that meet every fibre
in one point.

\section{Residual resolvability at every block}\label{sec:residual}

Fix a block $t$. By Lemma~\ref{lem:residual} we must find ten parallel
classes containing $t$ whose other blocks are exactly the $80$ blocks
disjoint from $t$. This is an exact cover problem: the columns are the $80$
blocks disjoint from $t$, and the rows are the parallel classes containing
$t$, each of which covers eight columns. The number of parallel classes
containing a given block ranges from $395$ to $709$, depending on the root.

Solving the exact cover problem at one representative of each of the eleven
block orbits gives eleven residual resolutions. These are
then transported along the automorphism group to all $117$ blocks and
re-verified one by one. The representatives are the blocks
\[
\begin{gathered}
\{0,1,2\},\ \{6,7,8\},\ \{0,3,6\},\ \{0,4,7\},\ \{0,9,18\},\ \{0,10,19\},\\
\{0,12,24\},\ \{0,13,25\},\ \{6,15,24\},\ \{6,16,25\},\ \{7,16,26\}.
\end{gathered}
\]
The block orbits and the numbers of parallel classes through their
representatives are as follows.
\begin{table}[ht]
\centering
\small
\setlength{\tabcolsep}{4.5pt}
\begin{tabular}{c|rrrrrrrrrrr}
\toprule
representative & 0&2&9&10&18&19&27&28&90&91&94\\
orbit size & 6&3&9&18&6&12&18&36&1&6&2\\
classes through it & 469&469&481&395&623&572&543&604&709&565&601\\
\bottomrule
\end{tabular}
\caption{The eleven block orbits of the automorphism group, and the number
of parallel classes containing each representative.}
\label{tab:orbits}
\end{table}

For example, at the root $t=\{0,1,2\}$ the first residual parallel class of
the certificate is
\[
\begin{gathered}
\{3,4,5\},\ \{9,10,11\},\ \{12,13,14\},\ \{18,19,20\},\\
\{21,22,23\},\ \{6,17,26\},\ \{7,15,25\},\ \{8,16,24\}.
\end{gathered}
\]
These eight blocks partition the $24$ points $3,\dots,26$.

The complete certificate lists, for each of the $117$ blocks, ten residual
parallel classes. The program \texttt{verify.py} checks this list in
\texttt{certificate.json} directly. Together with
Proposition~\ref{prop:nonaffine} this proves Theorem~\ref{thm:main}.

\section{An obstruction to fractional class covers}\label{sec:nocover}

A \emph{fractional class cover} assigns a nonnegative real weight $w_C$ to
each parallel class $C$, subject to
\begin{equation}\label{eq:frac-cover}
  \sum_{C\supseteq\{s,t\}}w_C=1
  \qquad\text{for every pair of disjoint blocks }s,t.
\end{equation}
The indicator of a class cover satisfies these equations. For any fixed
block $t$, summing over its $80$ disjoint partners counts each class through
$t$ eight times. Thus
\begin{equation}\label{eq:block-mass}
  \sum_{C\ni t} w_C=10.
\end{equation}

\subsection{A geometric proof}

\begin{proof}[Proof of Theorem~\ref{thm:nocover}]
Write a point as $(u,v,x)$, with base point $3u+v$ and fibre coordinate
$x$. The three layers $H_u$ of constant $u$ are affine planes of order
$3$. Their blocks consist of the three fibres and the nine triples with
fibre coordinates $(a,b,a+b)$ above $v=0,1,2$, respectively.
Indeed, negating the fibre coordinate on $v=2$ identifies the layers with
$\AG(2,3)$. Every other block meets each layer once.

Assign to a point the value $h=x$ in $H_0,H_1$ and $h=-x$ in $H_2$,
in $\F_3$. The sum of $h$ on every block meeting all three layers is zero,
since its point in $H_2$ receives the sum of the other two fibre
coordinates. Colour each block inside a layer by the sum of its $h$-values,
denoting the colours by $0,+,-$. Fibres have colour zero. On a non-fibre
block the colour equals $\pm 2(a+b)$, with a sign fixed by the layer.
Thus the three non-fibre blocks of each colour pass through the same point
of the fibre $v=2$. Each of the three non-fibre parallel directions in a
layer contains one block of each colour.

Let $P=P(C)$ and $M=M(C)$ count the positive and negative blocks of a
parallel class. Blocks of the same nonzero colour meet within each layer,
so $0\le P,M\le3$. The sum of $h$ over the point set is zero, giving
$P\equiv M\pmod3$. Consequently
\[
  Q(P,M)=P(P-3)+M(M-3)+4PM
\]
vanishes on $(0,0),(1,1),(3,0),(0,3)$ and takes the values $12$ and $36$
on the two remaining possibilities $(2,2)$ and $(3,3)$.

Suppose a fractional cover exists. There are nine positive blocks and
$27$ disjoint pairs of positive blocks, since such a pair uses two of the
three layers. The same counts hold for negative blocks. An opposite-colour
pair is disjoint in $54$ ways across layers and in nine ways within a
layer, one per non-fibre direction in each layer. By
\eqref{eq:frac-cover} and \eqref{eq:block-mass},
\begin{align*}
 \sum_C w_C P(C)&=90, &
 \sum_C w_C P(C)^2&=90+2\cdot27=144,\\
 \sum_C w_C P(C)M(C)&=54+9=63.
\end{align*}
The first two moments have the same values for $M$. Hence
\[
 \sum_C w_C Q(P(C),M(C))=2(144-3\cdot90)+4\cdot63=0.
\]
Every class of positive weight therefore has $Q=0$.

Fix the positive and negative blocks in one non-fibre direction of $H_0$.
Any positive-weight class containing this pair has $P=M=1$. If it uses
$e$ blocks meeting all three layers, it contains exactly $k=(9-e)/3$
blocks inside each layer. Our pair gives $k\ge2$. All its internal blocks
in $H_1$ and $H_2$ have colour zero. Two disjoint zero-colour blocks in
one layer must both be fibres, as the zero-colour non-fibre blocks share
a point and each meets every fibre.

If $k=2$, the three uncovered points in each of $H_1,H_2$ form a fibre
and have constant $v$. The uncovered points in $H_0$ form the third
block in the chosen direction, with three distinct $v$-coordinates. On
a block joining the layers the three $v$-coordinates sum to zero, since
the base points are collinear. The two constant coordinates would force
a constant coordinate in $H_0$, a contradiction. Thus $k=3$ and the
class contains every fibre in $H_1$ and $H_2$.

Repeat this argument for a second non-fibre direction in $H_0$. Each of
the two chosen opposite-colour pairs must receive total weight one. The
two sets of classes bearing this weight are disjoint, because lines of
distinct directions in $H_0$ meet. Every class in either set contains the
same two fibres of $H_1$, forcing their pair to receive weight at least
two. This contradicts \eqref{eq:frac-cover}.
\end{proof}

\subsection{A certificate on two roots}

The obstruction can also be localized to constraints incident with two
blocks. Number the blocks from zero, taking the nine fibres first and
then the remaining blocks in lexicographic order of $(i,j,k,x,y)$ from
the construction. The roots are $B_0=\{0,1,2\}$ and
$B_{100}=\{9,13,16\}$.
Exactly $40$ parallel classes contain both roots. Of these, $38$ can occur
in a complete residual resolution at $B_0$. Only one can occur at $B_{100}$,
namely the class with block numbers
\[
  \{0,1,2,6,7,8,100,104,105\}.
\]
All $14$ resolutions at $B_{100}$ require this class and none of the $420$
resolutions at $B_0$ contains it. To obtain these counts, fix a common
class and enumerate exact covers of the $72$ remaining disjoint partners
at each root. Each local resolution is counted once, by its unique class
containing the other root. Thus the two roots alone exclude an integral cover.

A short certificate with the same two roots excludes a fractional cover.
In Table~\ref{tab:two-roots} a row assigns the
given coefficient $d_p$ to each pair $p$ formed by its root and a listed
partner. All other coefficients are zero.
\begin{table}[ht]
\centering
\begin{tabular}{@{}rrl@{}}
\toprule
Root & Coefficient & Partner block numbers\\
\midrule
$0$   & $ 1$ & $2,101,103,105$\\
$0$   & $-1$ & $110,112,114$\\
$100$ & $ 2$ & $10,11,12,13,15,17$\\
$100$ & $-2$ & $8,30,35,46,53,93,98$\\
\bottomrule
\end{tabular}
\caption{Twenty disjoint block pairs certifying fractional infeasibility.}
\label{tab:two-roots}
\end{table}

For a parallel class $C$ put $d(C)=\sum_{p\subset C}d_p$, summing over
its $36$ block pairs. Enumerating the classes through either root gives
\[
\begin{array}{c|rrrr}
  d(C)&0&1&2&4\\ \hline
  \text{number of classes}&747&37&21&19 .
\end{array}
\]
To reproduce the count, fix a root, branch on each block through the least
uncovered point that avoids the blocks chosen so far, and record a class
when all points are covered. In the second enumeration omit completed
classes containing the first root. All other classes have $d(C)=0$.
Since $\sum_p d_p=4-3+12-14=-1$, summing the twenty equations
\eqref{eq:frac-cover} with these coefficients would give
$-1=\sum_C w_C d(C)\ge0$. A single root admits an integral solution by
Theorem~\ref{thm:main}. Hence two is the minimum number of roots whose
incident constraints can be infeasible in this design.

\subsection{The affine case}

The fractional obstruction distinguishes our example from $\AG(3,3)$.
Indeed, give weight one to each of its $13$ direction classes. This covers
every pair of parallel lines once. To cover the skew pairs, identify the
point set with $\F_9\times\F_3$, fix $\alpha\in\F_9\setminus\F_3$, and
consider the nine lines
\[
 L_a=\{((1+t\alpha)a,t):t\in\F_3\},\qquad a\in\F_9 .
\]
They partition the points because $1+t\alpha$ is always nonzero. Their
direction vectors $(\alpha a,1)$ are pairwise nonproportional, so every
pair is skew. Distribute total weight $117$ uniformly over the distinct
affine images of this class. The affine group is transitive on skew line
pairs: their two direction vectors and a vector between the lines form a
basis. Each line has $80-8=72$ skew partners. Thus the $117\cdot72/2$
skew pairs all receive weight $117\binom92/(117\cdot72/2)=1$, giving a
fractional class cover of $\AG(3,3)$.

\section{Further counterexamples and agreement at two roots}\label{sec:sampling}

For each of the twelve lines $\{i,j,k\}$ of $\AG(2,3)$, with $i<j<k$,
choose a Latin square $L_{ijk}$ of order $3$ on $\F_3$. Keep the nine
fibres and take the transversal blocks
$\{(i,x),(j,y),(k,L_{ijk}(x,y))\}$. The Latin square property gives a
unique block through any two points in different fibres. This is the
construction by transversal designs on the lines of the base plane that
occurs in the study of Steiner triple systems of prescribed ternary
rank~\cite{JT19,JMTW19}.

Every system obtained in this way also has the order-$9$ Latin square
description used by Tomar~\cite[Section~8]{Tom26}. Indeed, fix a parallel
class of three lines in the base plane. The three fibres above each line
induce an $\STS(9)$, hence a copy of $\AG(2,3)$. These three planes
partition the points. Each of the remaining $81$ blocks meets each plane
once. A point in the first plane and a point in the second determine a
unique point in the third. With labels on the three planes this gives a
Latin square of order $9$. Each of the four base directions gives such a
description.

On each base line we chose one of the twelve labelled Latin squares of
order $3$, uniformly and independently across lines. Thus the sample space
consists of $12^{12}$ labelled assignments. Its induced distribution on
isomorphism types weights each type by the number of assignments that
realize it. With seed $20261203$ we generated $60$ assignments. All $60$
systems have ternary rank $24$. The number of roots admitting a residual
resolution has the following distribution.
\[
\begin{array}{c|rrrrrrr}
 \text{roots} &117&116&115&114&113&112&111\\
 \text{systems}&29&5&7&2&3&1&3\\[2pt]
 \text{roots} &109&108&106&105&104&103&89\\
 \text{systems}&1&2&1&1&1&3&1
\end{array}
\]

A residual resolution at $t$ may be written as ten full parallel
classes containing $t$, by restoring $t$ to each of its classes. For
disjoint roots $t,u$, exactly one of these ten classes contains $u$.
We say that resolutions at $t$ and $u$ \emph{agree on the pair}
$\{t,u\}$ if they select the same full parallel class through both
roots. The resolutions used for one pair may be chosen independently
of those used for another.

\begin{proposition}\label{prop:sampling}
The sample contains $29$ pairwise nonisomorphic systems that are
residually resolvable at every block. All $60$ sampled systems have no
class cover. In exactly $26$ of the $29$ systems, every disjoint pair
of blocks admits residual resolutions agreeing on that pair.
Together with the system of Theorem~\ref{thm:main}, the sample gives
$30$ pairwise nonisomorphic counterexamples to Conjecture~$8.5$
of~\cite{Tom26}.
\end{proposition}

\begin{proof}
For each of the $60\cdot117$ rooted systems we solved the exact cover
problem on the $80$ blocks disjoint from the root. This gives the
distribution above. A failing root excludes a class cover in $31$ systems.
For each of the other $29$, exhaustive search on the $4680$ disjoint
block pairs excludes a class cover.

Let $N$ be the number of parallel classes and let $m$ be the minimum,
over all blocks $t$, of the number of parallel classes containing $t$.
Both are isomorphism invariants. Among the $29$ systems,
$5461\le N\le5681$, and only two values of $N$ are repeated. The three
systems with $N=5629$ have $m=402,373,361$, respectively, and the two
with $N=5577$ have $m=394,370$. Thus $(N,m)$ separates all $29$.
The system of Theorem~\ref{thm:main} has $N=7009$, and all $30$
systems have rank $24$, whereas $\AG(3,3)$ has rank $23$.

For a root $t$, form the set $E_t$ of full parallel classes that occur
in at least one residual resolution at $t$. To test membership for a
class $C$ through $t$, prescribe $C$ in the rooted exact cover problem
and solve for the remaining nine classes on the remaining $72$ blocks.
Resolutions at disjoint roots $t,u$ can agree on their pair exactly when
$E_t\cap E_u\ne\varnothing$. In $26$ systems this intersection is
nonempty for every disjoint pair. In trials $26$, $47$, and $56$, it is
empty for the respective pairs $(26,46)$, $(15,38)$, and $(14,26)$.
Trial and block numbers start at zero. The file \texttt{sample\_audit.csv}
records the results for each system.
\end{proof}

The $26$ examples distinguish agreement on every individual pair from
the simultaneous agreement required by a class cover. The classification
of Jungnickel, Magliveras, Tonchev and Wassermann~\cite{JMTW19} gives
$2624$ isomorphism types at rank $24$. The count of $30$ is a lower
bound on the number of those types that are residually resolvable at
every block.

\section{Verification and data}\label{sec:verification}
The companion archive, \emph{Residual Resolvability and Fractional Class
Covers in Steiner Triple Systems of Order 27: Reproducibility Package}
(version 1.0.0, \href{https://doi.org/10.5281/zenodo.24814188}{doi:10.5281/zenodo.24814188}),
contains the point and block tables, all $7009$ parallel classes of the
main example, its automorphisms, and the $117$ residual resolutions. For
each root the certificate checker tests two partitions. Each of the ten
rows must partition the $24$ outside points. Together the rows must
partition the $80$ blocks disjoint from the root. These tests establish
the local assertion without trusting the search that found the rows.

The program \texttt{verify.py} rebuilds the construction and
checks the main certificate. It also tests the integral class-cover
equations by exhaustive exact cover search using dancing
links~\cite{Knu00}. The search returns no solution after $4885$ nodes in
the supplied implementation. The independent program
\texttt{two\_roots.py} rebuilds all parallel classes from the
coordinates, enumerates the two sets of local resolutions and checks the
integer weights in Table~\ref{tab:two-roots}. The sample files give the
seeded generator, exact cover searches, pair tests and per-system results.
The archive README gives the commands and the block numbering. The Hexagon
source archive also includes the two Python checkers, the main certificate
and the sample results in the directory \texttt{anc/}.

\paragraph{AI use.}
OpenAI's ChatGPT (Codex) assisted with deriving the fractional obstruction,
developing the computational checks, and drafting the manuscript.
The author has checked and understood all parts of this contribution.

\end{document}